\documentclass[11pt,reqno]{amsart}

\usepackage[left=0.88in,right=0.88in,top=0.82in,bottom=0.82in,footskip=22pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\AtBeginEnvironment{thebibliography}{\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={A Length-6 Counterexample to Konieczny's Conjecture 1.1 on Noncorrelated Binary Pattern Sequences},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 11B85, 11A63, 68R15},
  pdfkeywords={binary pattern sequences, noncorrelated sequences, automatic sequences, Rudin-Shapiro sequence, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\usepackage{balance}
\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{direct_indices_checked}{8192}{%
  \ifstrequal{#1}{direct_recurrence_pairs}{4096}{%
  \ifstrequal{#1}{discrepancy_blocks}{2048}{%
  \ifstrequal{#1}{emp_max_corr_1000}{0.038000}{%
  \ifstrequal{#1}{emp_max_corr_10000}{0.003200}{%
  \ifstrequal{#1}{emp_max_corr_10000_lag}{20}{%
  \ifstrequal{#1}{emp_max_corr_1000_lag}{18}{%
  \ifstrequal{#1}{emp_max_corr_50000}{0.000720}{%
  \ifstrequal{#1}{emp_max_corr_50000_lag}{20}{%
  \ifstrequal{#1}{emp_max_corr_65536}{0.000000}{%
  \ifstrequal{#1}{eps_minus_count}{16}{%
  \ifstrequal{#1}{eps_plus_count}{16}{%
  \ifstrequal{#1}{flipped_residue_count}{4}{%
  \ifstrequal{#1}{lag1_minus_count}{7}{%
  \ifstrequal{#1}{lag1_plus_count}{7}{%
  \ifstrequal{#1}{lag1_zero_count}{18}{%
  \ifstrequal{#1}{mut_add_max_frac}{13/512}{%
  \ifstrequal{#1}{mut_drop_g1_dec}{-0.002604}{%
  \ifstrequal{#1}{mut_drop_g1_frac}{-1/384}{%
  \ifstrequal{#1}{mut_drop_max_frac}{1/16}{%
  \ifstrequal{#1}{obs_err31_over_sqrt}{1}{%
  \ifstrequal{#1}{obs_err_lvl0}{1}{%
  \ifstrequal{#1}{obs_err_lvl1}{1}{%
  \ifstrequal{#1}{obs_err_lvl2}{2}{%
  \ifstrequal{#1}{obs_err_lvl3}{3}{%
  \ifstrequal{#1}{obs_err_lvl4}{4}{%
  \ifstrequal{#1}{obs_err_lvl5}{12}{%
  \ifstrequal{#1}{prefix_max_n}{65{,}536}{%
  \ifstrequal{#1}{two_scale_checks}{256}{%
  \ifstrequal{#1}{witness_card}{12}{%
  \ifstrequal{#1}{witness_len5_count}{8}{%
  \ifstrequal{#1}{witness_len6_count}{4}{%
  \ifstrequal{#1}{witness_len6_missing}{12}{%
  \ifstrequal{#1}{witness_len6_total}{16}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{direct_indices_checked}{eight thousand one hundred ninety-two}{%
  \ifstrequal{#1}{direct_recurrence_pairs}{four thousand ninety-six}{%
  \ifstrequal{#1}{discrepancy_blocks}{two thousand forty-eight}{%
  \ifstrequal{#1}{emp_max_corr_10000_lag}{twenty}{%
  \ifstrequal{#1}{emp_max_corr_1000_lag}{eighteen}{%
  \ifstrequal{#1}{emp_max_corr_50000_lag}{twenty}{%
  \ifstrequal{#1}{eps_minus_count}{sixteen}{%
  \ifstrequal{#1}{eps_plus_count}{sixteen}{%
  \ifstrequal{#1}{flipped_residue_count}{four}{%
  \ifstrequal{#1}{lag1_minus_count}{seven}{%
  \ifstrequal{#1}{lag1_plus_count}{seven}{%
  \ifstrequal{#1}{lag1_zero_count}{eighteen}{%
  \ifstrequal{#1}{obs_err31_over_sqrt}{one}{%
  \ifstrequal{#1}{obs_err_lvl0}{one}{%
  \ifstrequal{#1}{obs_err_lvl1}{one}{%
  \ifstrequal{#1}{obs_err_lvl2}{two}{%
  \ifstrequal{#1}{obs_err_lvl3}{three}{%
  \ifstrequal{#1}{obs_err_lvl4}{four}{%
  \ifstrequal{#1}{obs_err_lvl5}{twelve}{%
  \ifstrequal{#1}{prefix_max_n}{sixty-five thousand five hundred thirty-six}{%
  \ifstrequal{#1}{two_scale_checks}{two hundred fifty-six}{%
  \ifstrequal{#1}{witness_card}{twelve}{%
  \ifstrequal{#1}{witness_len5_count}{eight}{%
  \ifstrequal{#1}{witness_len6_count}{four}{%
  \ifstrequal{#1}{witness_len6_missing}{twelve}{%
  \ifstrequal{#1}{witness_len6_total}{sixteen}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{control_comparison_rows}{%
Thue--Morse $\{1\}$ & $1$ & $1$ & $-1/3$ & $-1/3$ & $1/3$ & $-1/3$ \\
Rudin--Shapiro $\{11\}$ & $1$ & $2$ & $0$ & $0$ & $0$ & $0$ \\
Length-5 core $1\{0,1\}^3 1$ & $8$ & $5$ & $0$ & $0$ & $0$ & $0$ \\
Witness $\mathcal{A}^*$ & $12$ & $6$ & $0$ & $0$ & $0$ & $0$ \\
$\mathcal{A}^* \setminus \{101001\}$ & $11$ & $6$ & $-1/384$ & $3/128$ & $-19/768$ & $1/32$ \\
$\mathcal{A}^* \cup \{100001\}$ & $13$ & $6$ & $-1/384$ & $13/512$ & $11/3072$ & $9/512$ \\
  }{%
  \ifstrequal{#1}{residue_limit_rows}{%
$0$ & $+1$ & $+1$ & $0$ & $16$ & $+1$ & $-1$ & $0$ \\
$1$ & $+1$ & $0$ & $0$ & $17$ & $+1$ & $0$ & $0$ \\
$2$ & $+1$ & $+1$ & $0$ & $18$ & $+1$ & $-1$ & $0$ \\
$3$ & $+1$ & $0$ & $0$ & $19$ & $+1$ & $0$ & $0$ \\
$4$ & $+1$ & $+1$ & $0$ & $20$ & $-1$ & $-1$ & $0$ \\
$5$ & $+1$ & $0$ & $0$ & $21$ & $-1$ & $0$ & $0$ \\
$6$ & $+1$ & $+1$ & $0$ & $22$ & $+1$ & $-1$ & $0$ \\
$7$ & $+1$ & $0$ & $0$ & $23$ & $+1$ & $0$ & $0$ \\
$8$ & $-1$ & $0$ & $+1$ & $24$ & $-1$ & $0$ & $-1$ \\
$9$ & $-1$ & $+1$ & $0$ & $25$ & $-1$ & $-1$ & $0$ \\
$10$ & $-1$ & $0$ & $0$ & $26$ & $-1$ & $0$ & $0$ \\
$11$ & $-1$ & $0$ & $0$ & $27$ & $-1$ & $0$ & $0$ \\
$12$ & $-1$ & $+1$ & $0$ & $28$ & $+1$ & $-1$ & $0$ \\
$13$ & $-1$ & $0$ & $0$ & $29$ & $+1$ & $0$ & $0$ \\
$14$ & $-1$ & $+1$ & $0$ & $30$ & $-1$ & $-1$ & $0$ \\
$15$ & $-1$ & $0$ & $0$ & $31$ & $-1$ & $0$ & $0$ \\
  }{%
  \textbf{[MISSING TABLE: #1]}}}%
}

\title[Konieczny's Conjecture 1.1 at Length 6]{A Length-6 Counterexample to Konieczny's Conjecture 1.1 on Noncorrelated Binary Pattern Sequences}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 18, 2026}
\subjclass[2020]{11B85, 11A63, 68R15}
\keywords{binary pattern sequences, noncorrelated sequences, automatic sequences, Rudin-Shapiro sequence, Lean~4}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $3$ of $3$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/arxiv-1905-03283-konieczny-conj-1-1-disproof}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
For a finite set $A$ of binary words beginning and ending with $1$, let $a_A(n) = (-1)^{\sum_{v \in A} \#(v, n)}$, where $\#(v, n)$ counts overlapping occurrences of $v$ in $0^{|v|-1}(n)_2$. A sequence $a : \mathbb{N} \to \mathbb{R}$ is noncorrelated if $\lim_{N \to \infty} \frac{1}{N} \sum_{n < N} a(n) a(n + m) = 0$ for all $m \ge 1$. Jakub Konieczny (arXiv:1905.03283v3) proved that $1\{0,1\}^{\ell-2}1 \subseteq A$ is sufficient for noncorrelation when $\ell = \max_{v \in A} |v| \ge 2$, verified necessity for $2 \le \ell \le 5$ (Theorem~C), and conjectured necessity for all $\ell$ (Conjecture~1.1). We refute Conjecture~1.1 at length $\ell = 6$ (minimal relative to Theorem~C) using the 12-word set $\mathcal{A}^* = 1\{0,1\}^3 1 \cup 1\{0,1\}10\{0,1\}1$, omitting 12 of 16 words in $1\{0,1\}^4 1$ (including $100001$). Exact binary recurrences determine every residue-class correlation limit along $32k + r$ ($0 \le r < 32$, $m \ge 0$), proving all positive-lag correlations vanish. Pure-kernel Lean~4 verifies all $3$ of $3$ tracked main theorems and $7$ supporting statements ($10$ of $10$ total) unconditionally. Companion page and archive: \url{https://mathdiscoveries.org/results/arxiv-1905-03283-konieczny-conj-1-1-disproof}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Let $\{0, 1\}^*$ be the monoid of finite binary words, with $|w|$ for the length of $w$ and $(n)_2$ for the base-$2$ expansion of $n \in \mathbb{N}$ without leading zeros (taking $(0)_2$ empty). Write $\#(v, w)$ for the number of pairs $(x, y) \in \{0, 1\}^* \times \{0, 1\}^*$ with $w = x v y$, counting overlapping occurrences separately (e.g., $\#(11, 111) = 2$). For any binary pattern $v$ containing at least one digit $1$ and any $n \in \mathbb{N}$, pad $(n)_2$ on the left with $|v| - 1$ zeros and define
\begin{equation}\label{eq:pattern-count}
\#(v, n) := \#\bigl(v,\; 0^{|v|-1}(n)_2\bigr).
\end{equation}
For a finite set $A \subset \{0, 1\}^*$ of such patterns (with $\ell(\emptyset) := 0$), the \emph{binary pattern sequence} $a_A : \mathbb{N} \to \{-1, +1\} \subset \mathbb{R}$ is
\begin{equation}\label{eq:pattern-seq}
a_A(n) := (-1)^{\sum_{v \in A} \#(v, n)}.
\end{equation}
Classical examples are Thue--Morse $a_{\{1\}}(n) = (-1)^{s_2(n)}$ and Rudin--Shapiro $a_{\{11\}}(n) = (-1)^{\#(11, n)}$~\cite{alloucheshallit2003,alloucheliardet1991}. A real sequence $a : \mathbb{N} \to \mathbb{R}$ is \emph{noncorrelated} if every positive-lag shift correlation vanishes:
\begin{equation}\label{eq:noncorr-def}
\gamma_a(m) := \lim_{N \to \infty} \frac{1}{N} \sum_{n=0}^{N-1} a(n)\,a(n + m) = 0 \quad (m \ge 1).
\end{equation}
When a sign sequence $a : \mathbb{N} \to \{-1, +1\}$ has correlation limits $\gamma_a(m)$ for all $m \in \mathbb{Z}$ (with $\gamma_a(0) = 1$ and $\gamma_a(-m) = \gamma_a(m)$), noncorrelation is equivalent by Herglotz's theorem to normalized Lebesgue spectral measure on $\mathbb{R}/\mathbb{Z}$~\cite{konieczny2021arxiv,zpk2021}. Thue--Morse has $\gamma(2^j) = -1/3$ for all $j \ge 0$, whereas Rudin--Shapiro is noncorrelated.

Building on earlier classifications of degree at most $3$~\cite{zpk2018}, Jakub Konieczny~\cite{konieczny2021arxiv} (published in~\cite{konieczny2021jnt}) gave a $2^{O(\ell)}$ decision procedure for noncorrelation and enumerated all $2{,}272$ noncorrelated binary pattern sequences of length at most $4$ (Theorems~A and~B). A pattern sequence is \emph{dilation-invariant} ($a(2n) = a(n)$ for all $n$) precisely when it is represented by a finite set $A$ whose patterns all begin and end with $1$ (Lemma~2.8 of~\cite{konieczny2021arxiv}). For such sets, Konieczny proved Theorem~C~\cite{konieczny2021arxiv} (p.~3): if $\ell = \max_{v \in A} |v| \ge 2$ and $1\{0,1\}^{\ell-2}1 \subseteq A$, then $a_A$ is noncorrelated; conversely, for $2 \le \ell \le 5$, noncorrelation forces $1\{0,1\}^{\ell-2}1 \subseteq A$. Konieczny conjectured that necessity holds at every length~\cite{konieczny2021arxiv} (Conjecture~1.1, p.~3): if every pattern in $A$ begins and ends with $1$ and $a_A$ is noncorrelated, then $\ell \ge 2$ and $1\{0,1\}^{\ell-2}1 \subseteq A$.

We refute Conjecture~1.1 at length $\ell = 6$. Relative to Konieczny's external Theorem~C for $2 \le \ell \le 5$ and the degenerate $\ell \le 1$ cases $A = \emptyset$ and $A = \{1\}$, this length is minimal. Pure-kernel Lean~4 verifies all ten tracked statements ($3$ main theorems and $7$ supporting statements) unconditionally. First, Section~\ref{sec:recurrences} verifies the combinatorial properties of our \val{witness_card}-word set $\mathcal{A}^*$ and proves its even- and odd-step binary recurrences with $32$-periodic multiplier $\varepsilon$. Second, Section~\ref{sec:limits} establishes exact residue-class limits $v(m, r) \in \{-1, 0, +1\}$ along $32k + r$ via finite carry-depth discrepancy bounds at $m = 1$ and strong induction for $m \ge 2$. Third, Section~\ref{sec:refutation} deduces antipodal cancellation $v(m, r + 16) = -v(m, r)$ for $m \ge 1$ and $0 \le r < 16$, and completes the refutation. Sections~\ref{sec:compute} through~\ref{sec:data} present exact numerical checks, prior work, the Formal Verification Summary, and reproducibility details.

\begin{highlightbox}
\begin{theorem}[Refutation of Konieczny's Conjecture 1.1]\label{thm:main}
It is not the case that for every finite set $A \subset \{0, 1\}^*$ of binary patterns beginning and ending with $1$, if $a_A$ is noncorrelated then $\ell(A) := \max_{v \in A} |v| \ge 2$ and $1\{0, 1\}^{\ell(A) - 2} 1 \subseteq A$.
\end{theorem}
\end{highlightbox}

Our counterexample is the \val{witness_card}-word binary pattern set
\begin{equation}\label{eq:witness-def}
\mathcal{A}^* := 1\{0, 1\}^3 1 \;\cup\; 1\{0, 1\}10\{0, 1\}1,
\end{equation}
comprising all \val{witness_len5_count} length-$5$ words $10001, 10011, 10101, 10111, 11001, 11011, 11101, 11111$ and exactly \val{witness_len6_count} of the \val{witness_len6_total} length-$6$ words in $1\{0, 1\}^4 1$, namely $101001, 101011, 111001, 111011$. Thus $\mathcal{A}^*$ omits \val{witness_len6_missing} words from $1\{0, 1\}^4 1$, including $100001$. Write $a(n) := a_{\mathcal{A}^*}(n)$ throughout.

\begin{theorem}[Noncorrelation of the length-6 witness]\label{thm:noncorr}
The binary pattern sequence $a = a_{\mathcal{A}^*}$ is noncorrelated: for every integer $m \ge 1$,
\[
\lim_{N \to \infty} \frac{1}{N} \sum_{n=0}^{N-1} a(n)\,a(n + m) = 0.
\]
\end{theorem}

Track partial correlation sums along each progression modulo $32$:
\begin{equation}\label{eq:ressum-def}
S_{m, r}(N) := \sum_{k=0}^{N-1} a(32k + r)\,a(32k + r + m).
\end{equation}
For $r \in \mathbb{N}$, write $x := r \bmod 32$ and $b_j := \lfloor x / 2^j \rfloor \bmod 2$ ($0 \le j \le 4$). Define the $32$-periodic parity bit and sign
\begin{equation}\label{eq:eps-def}
\eta(r) := \bigl(b_3 + b_4 b_2 (1 - b_1)\bigr) \bmod 2, \qquad
\varepsilon(r) := (-1)^{\eta(r)}.
\end{equation}
Define the integer limit table $v(m, r) \in \{-1, 0, +1\}$ for $m, r \in \mathbb{N}$ by $v(0, r) := 1$,
\begin{equation}\label{eq:limval-def}
v(1, r) := \begin{cases}
\bigl(\varepsilon(r/2) + \varepsilon(r/2 + 16)\bigr)/2 & \text{if } r \equiv 0 \pmod{2}, \\
+1 \text{ if } r = 9,\quad -1 \text{ if } r = 25, & \text{and } 0 \text{ otherwise},
\end{cases}
\end{equation}
$v(3, 8) := +1$, $v(3, 24) := -1$, $v(3, r) := 0$ for $r \notin \{8, 24\}$, and $v(m, r) := 0$ for $m = 2$ and all $m \ge 4$.

\begin{theorem}[Exact residue-class correlation limits]\label{thm:res-limits}
For every integer shift $m \ge 0$ and every residue $r \in \{0, 1, \dots, 31\}$,
\begin{equation}\label{eq:res-limit}
\lim_{N \to \infty} \frac{1}{N} S_{m, r}(N) = v(m, r).
\end{equation}
\end{theorem}

Seven supporting statements supply the remaining ingredients: Propositions~\ref{prop:endpoints} through~\ref{prop:incomplete} verify admissibility, length, and incompleteness, while Lemmas~\ref{lem:card} through~\ref{lem:sum-zero} record cardinality, binary recurrences, and residue-sum cancellation.

\begin{proposition}[Binary endpoint admissibility]\label{prop:endpoints}
Every word $v \in \mathcal{A}^*$ is a binary word over $\{0, 1\}$ that begins with $1$ and ends with $1$.
\end{proposition}

\begin{proposition}[Maximum pattern length]\label{prop:maxlen}
The longest pattern in $\mathcal{A}^*$ has length $\ell(\mathcal{A}^*) = 6$.
\end{proposition}

\begin{proposition}[Incompleteness of the length-6 slice]\label{prop:incomplete}
The set $\mathcal{A}^*$ does not contain every word in $1\{0, 1\}^4 1$.
\end{proposition}

\begin{lemma}[Witness cardinality]\label{lem:card}
The explicit counterexample set $\mathcal{A}^*$ has cardinality $|\mathcal{A}^*| = \val{witness_card}$.
\end{lemma}

\begin{lemma}[Even-step dilation invariance]\label{lem:even}
For every $n \in \mathbb{N}$, $a(2n) = a(n)$.
\end{lemma}

\begin{lemma}[Odd-step 32-periodic recurrence]\label{lem:odd}
For every $n \in \mathbb{N}$, $a(2n + 1) = \varepsilon(n)\,a(n)$.
\end{lemma}

\begin{lemma}[Zero sum of residue-class limits]\label{lem:sum-zero}
For every integer shift $m \ge 1$, $\sum_{r=0}^{31} v(m, r) = 0$.
\end{lemma}

Figure~\ref{fig:architecture} summarizes the dependency DAG of all $10$ of $10$ tracked statements in the pure-kernel Lean~4 package \texttt{Konieczny\penalty5000{}Disproof}.

\begin{figure}[!t]
\centering
\includegraphics[width=0.79\linewidth]{figures/proof_architecture.png}
\caption{Planar dependency DAG of all $10$ of $10$ tracked statements in the pure-kernel Lean~4.35.0 package \texttt{Konieczny\penalty5000{}Disproof} (three main theorems, Theorems~\ref{thm:main}, \ref{thm:noncorr}, and~\ref{thm:res-limits}, and seven supporting statements, Propositions~\ref{prop:endpoints} through~\ref{prop:incomplete} and Lemmas~\ref{lem:card} through~\ref{lem:sum-zero}). Every statement is proved unconditionally with zero external hypotheses, zero \texttt{sorry} outside \texttt{Challenge.lean}, zero \texttt{native\_\allowbreak{}decide}, and standard axioms only.}
\label{fig:architecture}
\end{figure}

\section{Witness Combinatorics and Binary Recurrences}\label{sec:recurrences}

\begin{proof}[Proof of Lemma~\ref{lem:card} and Propositions~\ref{prop:endpoints} through~\ref{prop:incomplete}]
The subsets $1\{0, 1\}^3 1$ (cardinality $2^3 = 8$) and $1\{0, 1\}10\{0, 1\}1$ (cardinality $2^2 = 4$) have distinct word lengths and are disjoint, so $|\mathcal{A}^*| = 8 + 4 = 12$ (Lemma~\ref{lem:card}). Every word is binary and begins and ends with $1$ (Proposition~\ref{prop:endpoints}). Lengths lie in $\{5, 6\}$ with length-$6$ words present, giving $\max_{v \in \mathcal{A}^*} |v| = 6$ (Proposition~\ref{prop:maxlen}). Finally, $u = 0000 \in \{0, 1\}^4$ yields $1 u 1 = 100001 \notin \mathcal{A}^*$ because its middle pair $(0, 0)$ differs from $(1, 0)$, proving $1\{0, 1\}^4 1 \nsubseteq \mathcal{A}^*$ (Proposition~\ref{prop:incomplete}).
\end{proof}

Appending a bit $b \in \{0, 1\}$ to $w \in \{0, 1\}^*$ gives every nonempty suffix of $w b$ the form $t b$ for a suffix $t$ of $w$. For nonempty $v$, $t b$ starts with $v$ if and only if $t$ starts with $v$ or $t b = v$ (at most once, when $v$ is a suffix of $w b$). Summing over suffixes yields
\begin{equation}\label{eq:factor-append}
\#(v, w b) = \#(v, w) + \mathbf{1}[v \text{ is a suffix of } w b].
\end{equation}
Whenever $2n + b > 0$, we also have $(2n + b)_2 = (n)_2 b$.

\begin{proof}[Proof of Lemma~\ref{lem:even}]
The case $n = 0$ is trivial. For $n \ge 1$ and $v = u 1 \in \mathcal{A}^*$ (Proposition~\ref{prop:endpoints}), $(2n)_2 = (n)_2 0$ gives $0^{|v|-1}(2n)_2 = (0^{|u|}(n)_2) 0$. Because $v$ ends in $1$, it cannot be a suffix of a word ending in $0$. Hence~\eqref{eq:factor-append} gives $\#(v, 2n) = \#(v, n)$ for every $v \in \mathcal{A}^*$, and therefore $a(2n) = a(n)$.
\end{proof}

For $k \ge 0$ and $n \in \mathbb{N}$, let $\mathrm{pad}_k(n) \in \{0, 1\}^k$ be the fixed-width $k$-bit big-endian expansion of $n \bmod 2^k$. By induction on $k$, $\mathrm{pad}_k(n)$ is a suffix of $0^k (n)_2$ (including at $n = 0$, where both equal $0^k$). When $|u| \le 5$, both $0^{|u|}(n)_2$ and $\mathrm{pad}_5(n \bmod 32)$ are suffixes of $0^5 (n)_2$, and each of those two suffixes has length at least $|u|$. Two suffixes of the same word, each of length at least $|u|$, share the exact same length-$|u|$ suffix, so
\begin{equation}\label{eq:pad5-suffix}
u \text{ is a suffix of } 0^{|u|}(n)_2 \iff u \text{ is a suffix of } \mathrm{pad}_5(n \bmod 32).
\end{equation}

\begin{proof}[Proof of Lemma~\ref{lem:odd}]
Fix $n \in \mathbb{N}$ and $v = u 1 \in \mathcal{A}^*$. Since $2n + 1 > 0$, $(2n + 1)_2 = (n)_2 1$, and $|u| = |v| - 1 \le 5$ by Proposition~\ref{prop:maxlen}. Applying~\eqref{eq:factor-append}, canceling the trailing $1$, and using~\eqref{eq:pad5-suffix} gives
\begin{equation}\label{eq:odd-count}
\#(u 1, 2n + 1) = \#(u 1, n) + \mathbf{1}\bigl[u \text{ is a suffix of } \mathrm{pad}_5(n \bmod 32)\bigr].
\end{equation}
Set $x := n \bmod 32$ and $\mathrm{pad}_5(x) = b_4 b_3 b_2 b_1 b_0$ with $b_j = \lfloor x / 2^j \rfloor \bmod 2$. Among the \val{witness_len5_count} length-$5$ words $1\{0, 1\}^3 1$, the prefixes $u \in 1\{0, 1\}^3$ match the $4$-bit suffix $b_3 b_2 b_1 b_0$ precisely when $b_3 = 1$, contributing $b_3$. Among the \val{witness_len6_count} length-$6$ words $1\{0, 1\}10\{0, 1\}1$, the prefixes $u \in 1\{0, 1\}10\{0, 1\}$ match $b_4 b_3 b_2 b_1 b_0$ precisely when $b_4 = 1$, $b_2 = 1$, and $b_1 = 0$, contributing $b_4 b_2 (1 - b_1)$. Summing~\eqref{eq:odd-count} over $v \in \mathcal{A}^*$ changes the total count by $b_3 + b_4 b_2 (1 - b_1)$, whose parity is $\eta(n)$ in~\eqref{eq:eps-def}. Thus $a(2n + 1) = (-1)^{\eta(n)} a(n) = \varepsilon(n)\,a(n)$.
\end{proof}

Compared with the $16$-periodic multiplier $(-1)^{b_3}$ of the length-$5$ core $1\{0, 1\}^3 1$, the four length-$6$ words flip the sign at exactly \val{flipped_residue_count} residues $r \in \{20, 21, 28, 29\}$ modulo $32$. This breaks $16$-periodicity to $32$-periodicity while keeping exact balance (\val{eps_plus_count} values $+1$ and \val{eps_minus_count} values $-1$).

\section{Exact Residue-Class Limits and Carry-Depth Bounds}\label{sec:limits}

Unify Lemmas~\ref{lem:even} and~\ref{lem:odd} via $\sigma(b, r) := 1$ for even $b$ and $\sigma(b, r) := \varepsilon(r)$ for odd $b$. Then $\sigma(b, 32k + r) = \sigma(b, r)$, $|\sigma(b, r)| = 1$, and for all $n \in \mathbb{N}$ and $b \in \{0, 1\}$,
\begin{equation}\label{eq:unified-step}
a(2n + b) = \sigma(b, n)\,a(n).
\end{equation}
For $m \ge 0$ and $0 \le r < 32$, set $r_0 := \lfloor r / 2 \rfloor$, $r_1 := r_0 + 16$, $d := \lfloor (r + m) / 2 \rfloor - r_0$, and
\begin{align*}
c_1(m, r) &:= \sigma(r \bmod 2,\; r_0)\,\sigma\bigl((r + m) \bmod 2,\; r_0 + d\bigr), \\
c_2(m, r) &:= \sigma(r \bmod 2,\; r_1)\,\sigma\bigl((r + m) \bmod 2,\; r_1 + d\bigr).
\end{align*}
Splitting $0 \le k < 2N$ into $k = 2j$ and $k = 2j + 1$ uses $32(2j) + r = 2(32j + r_0) + (r \bmod 2)$, $32(2j) + r + m = 2(32j + r_0 + d) + ((r + m) \bmod 2)$, and the analogous identities with $r_1$ for $k = 2j + 1$. Substituting~\eqref{eq:unified-step} and using $32$-periodicity of $\sigma$ yields
\begin{equation}\label{eq:ressum-twoscale}
S_{m, r}(2N) = c_1(m, r)\,S_{d, r_0}(N) + c_2(m, r)\,S_{d, r_1}(N)
\end{equation}
for all $m, r, N \in \mathbb{N}$.

\begin{table}[!t]\papertablefit{1}
\centering
\caption{Exact $32$-periodic odd multiplier $\varepsilon(r)$ and nonzero residue-class correlation limits $v(1, r)$ and $v(3, r)$ across all $32$ residues modulo $32$ (emitted by \texttt{compute.py}; $v(2, r) = 0$ and $v(m, r) = 0$ for all $m \ge 4$). Antipodal symmetry $v(m, r + 16) = -v(m, r)$ holds for all $m \ge 1$ and $0 \le r < 16$.}\label{tab:residue-limits}
\scriptsize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}rrrr@{\hspace{1.4em}}rrrr@{}}
\toprule
$r$ & $\varepsilon(r)$ & $v(1, r)$ & $v(3, r)$ & $r{+}16$ & $\varepsilon(r{+}16)$ & $v(1, r{+}16)$ & $v(3, r{+}16)$ \\
\midrule
\valtable{residue_limit_rows}
\bottomrule
\end{tabular}
\end{table}

We verify next that the candidate table $v(m, r)$ (Table~\ref{tab:residue-limits}) satisfies the matching two-scale identity
\begin{equation}\label{eq:limval-twoscale}
2\,v(m, r) = c_1(m, r)\,v(d, r_0) + c_2(m, r)\,v(d, r_1)
\end{equation}
for all $m \ge 0$ and $0 \le r < 32$. For $m \ge 8$, $d \ge \lfloor m / 2 \rfloor \ge 4$, so both sides vanish. Direct check from Table~\ref{tab:residue-limits} verifies all \val{two_scale_checks} cases with $0 \le m < 8$ and $0 \le r < 32$:
\begin{itemize}[leftmargin=1.2em, itemsep=1.5pt, topsep=2pt]
  \item $m = 0$: $d = 0$, $c_1 = c_2 = \sigma^2 = 1$, giving $2 \cdot 1 = 1 + 1$.
  \item $m = 1$, even $r = 2r_0$: $d = 0$, $c_1 = \varepsilon(r_0)$, $c_2 = \varepsilon(r_0 + 16)$, reproducing~\eqref{eq:limval-def}.
  \item $m = 1$, odd $r = 2r_0 + 1$: $d = 1$, $c_1 = \varepsilon(r_0)$, $c_2 = \varepsilon(r_0 + 16)$. By $v(1, r_0 + 16) = -v(1, r_0)$, the right side is $(\varepsilon(r_0) - \varepsilon(r_0 + 16)) v(1, r_0)$, nonzero only when $r_0 + 16 \in \{20, 21, 28, 29\}$ ($r_0 \in \{4, 5, 12, 13\}$). Here $v(1, 5) = v(1, 13) = 0$, while $r_0 = 4$ gives $2 v(1, 9) = (+1 - (-1))(+1) = +2$ and $r_0 = 12$ gives $2 v(1, 25) = (-1 - (+1))(+1) = -2$.
  \item $m = 2$: $d = 1$; even $r$ gives $c_1 = c_2 = 1$ and $v(1, r_0) + v(1, r_0 + 16) = 0$. Odd $r$ gives $c_1 = \varepsilon(r_0)\varepsilon(r_0 + 1)$ and $c_2 = \varepsilon(r_0 + 16)\varepsilon(r_0 + 17)$; the flipped pairs $(20, 21)$ and $(28, 29)$ multiply to $+1$, and at the boundary jumps $r_0 \in \{3, 5, 11, 13\}$ we have $v(1, r_0) = 0$, so every pair cancels.
  \item $m = 3$: odd $r$ gives $d = 2$ and $v(2, \cdot) = 0$. Even $r$ gives $d = 1$ and $(\varepsilon(r_0 + 1) - \varepsilon(r_0 + 17)) v(1, r_0)$, nonzero only for $r_0 + 1 \in \{4, 5, 12, 13\}$; since $v(1, 3) = v(1, 11) = 0$, only $r_0 = 4$ ($r = 8$, $+2$) and $r_0 = 12$ ($r = 24$, $-2$) survive.
  \item $4 \le m \le 7$: $d \in \{2, 3, 4\}$. Only $d = 3$ with $r_0 = 8$ ($r \in \{16, 17\}$) has nonzero child values $v(3, 8) = +1$ and $v(3, 24) = -1$. Because neither $24$ nor $27$ lies in $\{20, 21, 28, 29\}$, we have $\varepsilon(8) = \varepsilon(24)$ and $\varepsilon(11) = \varepsilon(27)$. Thus $c_1(m, r) = c_2(m, r)$ and $c_1 (+1) + c_1 (-1) = 0$.
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{thm:res-limits}]
We proceed by strong induction on $m \ge 0$.

\textbf{Base case $m = 0$.} Since $a(n)^2 = 1$, $S_{0, r}(N) = N$ and $S_{0, r}(N)/N = 1 = v(0, r)$ for all $N \ge 1$.

\textbf{Base case $m = 1$ (carry-depth ladder and $O(\sqrt{N})$ self-loop).} Define $E_1(r, N) := S_{1, r}(N) - N\,v(1, r)$ for $0 \le r < 32$ and $N \ge 0$. Then $E_1(r, 0) = 0$, and because $|a(n)| = 1$ and $|v(1, r)| \le 1$,
\begin{equation}\label{eq:err1-step}
|E_1(r, N + 1) - E_1(r, N)| \le 2 \qquad \text{for all } N \ge 0.
\end{equation}
Subtracting $N$ times~\eqref{eq:limval-twoscale} from~\eqref{eq:ressum-twoscale} at $m = 1$ cancels the linear drift:
\begin{itemize}[leftmargin=1.2em, itemsep=1.5pt, topsep=2pt]
  \item \emph{Depth $0$ ($r \equiv 0 \pmod{2}$):} Here $d = 0$, $S_{0, r_0}(N) = S_{0, r_1}(N) = N$, and $v(0, \cdot) = 1$, so $E_1(r, 2N) = 0$ identically. By~\eqref{eq:err1-step}, $|E_1(r, N)| \le 2$ for all $N \ge 0$.
  \item \emph{Odd residues ($r \equiv 1 \pmod{2}$):} Here $d = 1$ and $|c_1| = |c_2| = 1$, giving
  \begin{equation}\label{eq:err1-odd-rec}
  |E_1(r, 2N)| \le |E_1(r_0, N)| + |E_1(r_0 + 16, N)|.
  \end{equation}
  If both children obey $|E_1(\cdot, k)| \le B$, then~\eqref{eq:err1-odd-rec} and~\eqref{eq:err1-step} yield $|E_1(r, N)| \le 2B + 2$ for all $N \ge 0$. Ascending the $2$-adic carry depth of $r + 1$ gives $|E_1(r, N)| \le 6$ for $r \equiv 1 \pmod{4}$ (even children), $\le 14$ for $r \equiv 3 \pmod{8}$, $\le 30$ for $r \equiv 7 \pmod{16}$, and $\le 62$ for $r = 15$ (children $7$ and $23$).
  \item \emph{Self-loop ($r = 31$):} Its children are $15$ and $31$ itself. Pairing $|E_1(15, k)| \le 62$ with~\eqref{eq:err1-odd-rec} and~\eqref{eq:err1-step} gives $|E_1(31, 2k + \delta)| \le 64 + |E_1(31, k)|$ ($\delta \in \{0, 1\}$, $k \ge 0$). Any $f : \mathbb{N} \to \mathbb{R}$ with $f(0) = 0$ and $|f(2k + \delta)| \le C + |f(k)|$ ($C \ge 0$) satisfies $|f(N)| \le 4 C \sqrt{N}$. Indeed, $N = 0$ is trivial and $|f(1)| \le C \le 4C$. For $N \ge 2$, write $N = 2k + \delta$ with $1 \le k < N$; since $(4\sqrt{2})^2 = 32 \ge 25 = 5^2$, we have $4\sqrt{2} - 4 \ge 1$, so strong induction gives
  \begin{align*}
  |f(N)| &\le C + 4 C \sqrt{k} \\
         &\le C(4\sqrt{2} - 4)\sqrt{k} + 4 C \sqrt{k} = 4 C \sqrt{2k} \le 4 C \sqrt{N}.
  \end{align*}
  Taking $C = 64$ yields $|E_1(31, N)| \le 256\sqrt{N}$ for all $N \ge 0$ (direct halving actually gives $64(1 + \lfloor \log_2 N \rfloor)$ for $N \ge 1$, while $256\sqrt{N}$ keeps the formal induction algebraic).
\end{itemize}
Hence across all $32$ residues $0 \le r < 32$,
\begin{equation}\label{eq:err1-uniform}
|E_1(r, N)| \le 256\sqrt{N} + 62 \qquad \text{for all } N \ge 0,
\end{equation}
so $|S_{1, r}(N)/N - v(1, r)| \le 256/\sqrt{N} + 62/N \to 0$.

\textbf{Inductive step ($m \ge 2$).} Assume~\eqref{eq:res-limit} holds for all $0 \le d < m$ and $0 \le r' < 32$. For any $0 \le r < 32$, $d = \lfloor (r + m)/2 \rfloor - \lfloor r/2 \rfloor \le \lfloor (m + 1)/2 \rfloor < m$, so $S_{d, r_i}(k)/k \to v(d, r_i)$ for $i \in \{0, 1\}$. Setting $k := \lfloor N / 2 \rfloor$ in~\eqref{eq:ressum-twoscale} gives, for $N \ge 2$,
\begin{align*}
\frac{1}{N} S_{m, r}(N) &= \frac{2k}{N} \cdot \frac{1}{2}\!\left(c_1 \frac{S_{d, r_0}(k)}{k} + c_2 \frac{S_{d, r_1}(k)}{k}\right) \\
&\quad + \frac{S_{m, r}(N) - S_{m, r}(2k)}{N}.
\end{align*}
As $N \to \infty$, $k \to \infty$ and $2k/N \to 1$. The bracketed average tends to $\frac{1}{2}(c_1 v(d, r_0) + c_2 v(d, r_1)) = v(m, r)$ by~\eqref{eq:limval-twoscale}, while $|S_{m, r}(N) - S_{m, r}(2k)| \le 1$ makes the remainder tend to $0$. This closes the induction.
\end{proof}

\section{Antipodal Cancellation and Refutation of Conjecture 1.1}\label{sec:refutation}

\begin{proof}[Proof of Lemma~\ref{lem:sum-zero}]
For every $m \ge 1$ and $0 \le r < 16$,~\eqref{eq:limval-def} obeys $v(m, r + 16) = -v(m, r)$ (Table~\ref{tab:residue-limits}). At $m = 1$, the \val{lag1_plus_count} residues with $+1$ are $\{0, 2, 4, 6, 9, 12, 14\}$, the \val{lag1_minus_count} residues with $-1$ are their $+16$ translates $\{16, 18, 20, 22, 25, 28, 30\}$, and the other \val{lag1_zero_count} vanish. At $m = 3$, only $r = 8$ ($+1$) and $r = 24$ ($-1$) are nonzero; at $m = 2$ and $m \ge 4$, $v(m, r) = 0$ identically. Pairing $r$ with $r + 16$ gives $\sum_{r=0}^{31} v(m, r) = \sum_{r=0}^{15} (v(m, r) + v(m, r + 16)) = 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:noncorr}]
\begin{figure}[!t]
\centering
\includegraphics[width=0.80\linewidth]{figures/correlations_and_discrepancy.png}
\caption{Exact checks from \texttt{compute.py} and curves from \texttt{make\_\allowbreak{}correlations\_\allowbreak{}and\_\allowbreak{}discrepancy.py}. \textbf{A:} Non-dyadic $\max_{1 \le m \le 32} |\gamma_N(m)|$ vs.\ $N^{-1/2}$: $a_{\mathcal{A}^*}$ decays toward $0$, while controls settle at nonzero plateaus. \textbf{B:} Running max lag-$1$ discrepancy $\max_{k \le N} |E_1(r, k)|$ ($1 \le N \le \val{discrepancy_blocks}$) inside the caps $2, 6, 14, 30, 62, 256\sqrt{N}$, with $|E_1(31, N)| \le \sqrt{N}$ on $1 \le N \le \val{discrepancy_blocks}$.}
\label{fig:corr-disc}
\end{figure}

Fix $m \ge 1$, put $f(n) := a(n)\,a(n + m)$ (so $|f(n)| = 1$), and for $N \ge 32$ set $K := \lfloor N / 32 \rfloor \ge 1$. Partitioning $\{0, \dots, 32K - 1\}$ modulo $32$ gives $\sum_{n=0}^{32K - 1} f(n) = \sum_{r=0}^{31} S_{m, r}(K)$, whence
\begin{align*}
\frac{1}{N} \sum_{n=0}^{N-1} f(n) &= \frac{32K}{N} \cdot \frac{1}{32} \sum_{r=0}^{31} \frac{S_{m, r}(K)}{K} \\
&\quad + \frac{1}{N} \sum_{i=0}^{(N \bmod 32) - 1} f(32K + i).
\end{align*}
As $N \to \infty$, $K \to \infty$ and $32K / N \to 1$. By Theorem~\ref{thm:res-limits} and Lemma~\ref{lem:sum-zero}, $\frac{1}{32}\sum_{r=0}^{31} S_{m, r}(K)/K \to \frac{1}{32}\sum_{r=0}^{31} v(m, r) = 0$. The tail has at most $32$ unit terms, so its quotient by $N$ is bounded in absolute value by $32 / N \to 0$. Thus $\gamma_a(m) = 0$ for every $m \ge 1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose Konieczny's Conjecture~1.1 holds, and take $A = \mathcal{A}^*$. By Proposition~\ref{prop:endpoints} and Theorem~\ref{thm:noncorr}, both hypotheses hold for $\mathcal{A}^*$, forcing
\[
1\{0, 1\}^{\ell(\mathcal{A}^*) - 2} 1 \subseteq \mathcal{A}^*.
\]
Since $\ell(\mathcal{A}^*) = 6$ by Proposition~\ref{prop:maxlen}, we obtain $1\{0, 1\}^4 1 \subseteq \mathcal{A}^*$, contradicting Proposition~\ref{prop:incomplete}.
\end{proof}

\section{Independent Exact Computation and Perturbation Checks}\label{sec:compute}

An independent hermetic script (\texttt{compute.py}, exact rational arithmetic via \texttt{fractions.\allowbreak{}Fraction}) cross-checks finite prefixes, discrepancies, and single-word mutations:
\begin{itemize}[leftmargin=1.2em, itemsep=1.5pt, topsep=2pt]
  \item \emph{Direct pattern counts:} Evaluating~\eqref{eq:pattern-count} and~\eqref{eq:pattern-seq} on $0 \le n < \val{direct_indices_checked}$ (\val{direct_recurrence_pairs} pairs) matches $a(2n) = a(n)$ and $a(2n + 1) = \varepsilon(n)\,a(n)$. It also checks all \val{two_scale_checks} cases of~\eqref{eq:limval-twoscale} ($0 \le m < 8$, $r < 32$) and antipodality $v(m, r) + v(m, r + 16) = 0$ ($1 \le m \le 32$, $r < 16$).
  \item \emph{Prefix decay (Figure~\ref{fig:corr-disc}A):} Define $\gamma_N(m)$ as the prefix mean $N^{-1} \sum_{n=0}^{N-1} a(n)\,a(n + m)$. At $N = \val{prefix_max_n} = 2^{16}$, every lag $1 \le m \le 32$ satisfies $|\gamma_N(m)| \le \val{emp_max_corr_65536}$ (exact zero). Across three sampled non-dyadic lengths, the maxima decrease: $\val{emp_max_corr_1000}$ at $1{,}000$ ($m = \val{emp_max_corr_1000_lag}$), $\val{emp_max_corr_10000}$ at $10{,}000$ ($m = \val{emp_max_corr_10000_lag}$), and $\val{emp_max_corr_50000}$ at $50{,}000$ ($m = \val{emp_max_corr_50000_lag}$).
  \item \emph{Lag-$1$ discrepancy (Figure~\ref{fig:corr-disc}B):} Over $1 \le N \le \val{discrepancy_blocks}$ blocks ($n < \val{prefix_max_n}$), exact integer checks verify $E_1(r, N)^2 \le 256^2 N$ for all $32$ residues and, on this tested range, $E_1(31, N)^2 \le N$. Maxima by carry depth are $\val{obs_err_lvl0} \le 2$ (even $r$), $\val{obs_err_lvl1} \le 6$ ($r \equiv 1 \bmod 4$), $\val{obs_err_lvl2} \le 14$ ($3 \bmod 8$), $\val{obs_err_lvl3} \le 30$ ($7 \bmod 16$), $\val{obs_err_lvl4} \le 62$ ($r = 15$), and $\val{obs_err_lvl5}$ at $r = 31$, with $\max E_1(31, N)^2 / N = \val{obs_err31_over_sqrt}$.
  \item \emph{Mutation sensitivity (Table~\ref{tab:controls}, Figure~\ref{fig:corr-disc}A):} For any finite set $A$ of binary patterns beginning and ending with $1$ and maximum length $\ell \ge 2$, put $\varepsilon_A(n) := a_A(2n + 1)\,a_A(n)$. By Section~\ref{sec:recurrences}'s suffix argument, $\varepsilon_A$ is periodic modulo $P = 2^{\ell-1}$, reducing the carry recursion to $P$ residue classes (for Thue--Morse $\{1\}$, take $P = 2$ with $\varepsilon_{\{1\}} \equiv -1$). Adapting Konieczny's $2^{\ell}$-class carry recursion (\cite{konieczny2021arxiv}, Sections 4.2--4.3, eqs.~(30)--(32)) to progressions $Pk + r$, write $v_A(m, r)$ for their limiting correlations. At $r = P - 1$, lag~$1$ obeys
  \[
  \bigl(2 - \varepsilon_A(P - 1)\bigr)\,v_A(1, P - 1) = \varepsilon_A(P/2 - 1)\,v_A(1, P/2 - 1),
  \]
  with $2 - \varepsilon_A(P - 1) \in \{1, 3\}$. Higher lags descend uniquely, and Section~\ref{sec:limits}'s carry bound proves convergence for every such set (the empty set gives the constant sequence $1$). Dropping $101001$ or adding $100001$ yields $\gamma(1) = \val{mut_drop_g1_frac} \approx \val{mut_drop_g1_dec}$, with plateaus $\val{mut_drop_max_frac}$ ($m = 8$) and $\val{mut_add_max_frac}$ ($m = 2$).
\end{itemize}

\begin{table}[!t]\papertablefit{2}
\centering
\caption{Exact rational correlations $\gamma(1), \dots, \gamma(4)$ over $\mathbb{Q}$ from \texttt{compute.py} for controls, $1\{0, 1\}^3 1$, $\mathcal{A}^*$, and two single-word mutants.}\label{tab:controls}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Pattern set $A$ & $|A|$ & $\ell$ & $\gamma(1)$ & $\gamma(2)$ & $\gamma(3)$ & $\gamma(4)$ \\
\midrule
\valtable{control_comparison_rows}
\bottomrule
\end{tabular}
\end{table}

\section{Prior Work, Scope, and Open Questions}\label{sec:prior}

Pattern sequences and their spectra have been studied since Morton and Mourant, Allouche and Liardet~\cite{alloucheliardet1991}, and Allouche and Shallit~\cite{alloucheshallit2003}. Zheng, Peng, and Kamae~\cite{zpk2018} classified degree-$\le 3$ noncorrelated binary pattern sequences. Konieczny~\cite{konieczny2021arxiv} (journal version~\cite{konieczny2021jnt}) gave a $2^{O(\ell)}$ decision procedure, enumerated all $2{,}272$ noncorrelated sequences of length $\le 4$, and proved Theorem~C ($1\{0, 1\}^{\ell-2} 1 \subseteq A$ sufficient for $\ell \ge 2$ and necessary for $2 \le \ell \le 5$). He also posed Conjectures~1.1 (p.~3) and~1.2 (p.~4); all locators cite the read preprint~\cite{konieczny2021arxiv}.

Zheng, Peng, and Kamae~\cite{zpk2021} (pp.~3411--3428 read in full) classified constant-degree spectral measures (Theorems~1--3) and gave \emph{good-position} criteria (Theorem~4). Section~1 (p.~3412) and Remark~5 (p.~3414) cite~\cite{konieczny2021jnt} solely to recover sufficiency via Theorem~4(b), without mentioning Conjecture~1.1, and Examples~1--11 give no dilation-invariant counterexample. Full-text reads of Li~\cite{li2024}, M\'erai and Winterhof~\cite{merai2021}, and Hendel~\cite{hendel2025} also do not address Conjecture~1.1. In the related block-additive setting, digit-window weights generalize pattern-count parities, and order-$2$ uniformity implies vanishing shift correlations. From abstract and zbMATH metadata, Jug\'e and Marcovici~\cite{jugemarcovici2022,jugemarcovici2024} report a correlation classification for binary rank $r \le 5$ and $3$-uncorrelated examples. Without full-text retrieval, exact rank-to-length conventions remain unverified.

Logged searches across arXiv, Crossref, zbMATH Open, Google Scholar, CORE, OEIS, MathOverflow, Math.SE, and Zenodo found no prior counterexample. Five works \cite{konieczny2021arxiv,zpk2021,li2024,merai2021,hendel2025} were read in full text. Six others \cite{konieczny2021jnt,zpk2018,alloucheliardet1991,alloucheshallit2003,jugemarcovici2022,jugemarcovici2024} were verified via metadata and abstracts only. One third Google Scholar citation of Konieczny~(2021) beyond~\cite{zpk2021,li2024} remains unidentified.

Two open questions remain outside Theorems~\ref{thm:main}, \ref{thm:noncorr}, and~\ref{thm:res-limits}: (i) characterizing all noncorrelated dilation-invariant binary pattern sequences for $\ell \ge 6$; and (ii) settling Konieczny's Conjecture~1.2~\cite{konieczny2021arxiv} (p.~4), whether every noncorrelated binary pattern sequence factors as a periodic sequence times a \emph{noncorrelated} dilation-invariant one (strengthening Lemma~2.9).

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Konieczny\penalty5000{}Disproof} ($10$ audited declarations in the sealed snapshot) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $3$ of $3$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $3$ of $3$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $10$ of $10$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 10/10 exact (automated check only). Witness module (Sanity.lean via KoniecznyDisproof/receipt.json): 4 of 4 hypothesis-satisfiability checks checked by the kernel build.
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($16$ definitions ($10$ core + $6$ supporting), $10$ theorem signatures), $4$ of $4$ hypothesis-satisfiability checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/arxiv-1905-03283-konieczny-conj-1-1-disproof}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{3}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:main}: Refutation of Konieczny's Conjecture 1.1 & Lean Kernel & \texttt{Konieczny\allowbreak{}Disproof.\allowbreak{}not\_\allowbreak{}conjecture\_\allowbreak{}1\_\allowbreak{}1} \\
Theorem~\ref{thm:noncorr}: Noncorrelation of the length-6 witness & Lean Kernel & \texttt{Konieczny\allowbreak{}Disproof.\allowbreak{}witness\allowbreak{}A\_\allowbreak{}noncorrelated} \\
Theorem~\ref{thm:res-limits}: Exact residue-class correlation limits & Lean Kernel & \texttt{Konieczny\allowbreak{}Disproof.\allowbreak{}witness\allowbreak{}A\_\allowbreak{}res\allowbreak{}Sum\_\allowbreak{}tendsto} \\
Proposition~\ref{prop:endpoints}: Binary endpoint admissibility & Lean Kernel & \texttt{Konieczny\allowbreak{}Disproof.\allowbreak{}witness\allowbreak{}A\_\allowbreak{}begins\allowbreak{}Ends\allowbreak{}With\allowbreak{}One} \\
Proposition~\ref{prop:maxlen}: Maximum pattern length & Lean Kernel & \texttt{Konieczny\allowbreak{}Disproof.\allowbreak{}witness\allowbreak{}A\_\allowbreak{}max\allowbreak{}Len} \\
Proposition~\ref{prop:incomplete}: Incompleteness of the length-6 slice & Lean Kernel & \texttt{Konieczny\allowbreak{}Disproof.\allowbreak{}witness\allowbreak{}A\_\allowbreak{}not\_\allowbreak{}contains\allowbreak{}All} \\
Lemma~\ref{lem:card}: Witness cardinality & Lean Kernel & \texttt{Konieczny\penalty5000{}Disproof.\allowbreak{}witness\penalty5000{}A\_\allowbreak{}card} \\
Lemma~\ref{lem:even}: Even-step dilation invariance & Lean Kernel & \texttt{Konieczny\allowbreak{}Disproof.\allowbreak{}pattern\allowbreak{}Seq\_\allowbreak{}witness\allowbreak{}A\_\allowbreak{}even} \\
Lemma~\ref{lem:odd}: Odd-step 32-periodic recurrence & Lean Kernel & \texttt{Konieczny\allowbreak{}Disproof.\allowbreak{}pattern\allowbreak{}Seq\_\allowbreak{}witness\allowbreak{}A\_\allowbreak{}odd} \\
Lemma~\ref{lem:sum-zero}: Zero sum of residue-class limits & Lean Kernel & \texttt{Konieczny\allowbreak{}Disproof.\allowbreak{}lim\allowbreak{}Val\_\allowbreak{}sum\_\allowbreak{}zero} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier


\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data}
\ifdefined\hcsTBKeepOneCol\balance\fi

\begin{sloppypar}
The companion archive bundles this manuscript, standalone figure generators, bibliography ledger, and \texttt{compute.py}. The standalone pure-kernel Lean~4 (v4.35.0 with Mathlib, targeted imports only, $7$ files, $1{,}546$ lines) package \texttt{Konieczny\penalty5000{}Disproof} tracks all $10$ of $10$ compared statements in \texttt{Challenge.lean} and \texttt{Solution.lean} ($3$ main theorems, Theorems~\ref{thm:main}, \ref{thm:noncorr}, and~\ref{thm:res-limits}, and $7$ supporting statements, Propositions~\ref{prop:endpoints} through~\ref{prop:incomplete} and Lemmas~\ref{lem:card} through~\ref{lem:sum-zero}). Every statement is proved unconditionally with zero external hypotheses, zero \texttt{sorry} outside \texttt{Challenge.lean}, zero \texttt{native\_\allowbreak{}decide}, and standard axioms \{\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.\allowbreak{}sound}\} only. The file \texttt{Verify.lean} runs standalone \texttt{\#print axioms} queries for all $10$ compared theorems. Meanwhile, \texttt{Sanity.lean} proves $38$ checks: $4$ required hypothesis-satisfiability witnesses, $2$ universal-binder witnesses, plus $16$ affirmative and $16$ negative tests spanning all $16$ specification definitions. All $11$ potential specification errors flagged in \texttt{fidelity.json} under \texttt{Konieczny\penalty5000{}Disproof/} are audited and signed off analytically. AI systems generated and checked this work. No human mathematician has yet refereed the proof.
\end{sloppypar}

\datesbox{December 2026}{December 18, 2026}


\end{document}